%% file: main.tex
\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Hamilton decompositions of transposition graphs and Cartesian products},
  pdfauthor={Emma Vine},pdfsubject={Hamilton cycles and graph decompositions},
  pdfkeywords={transposition graph, bubble-sort graph, Hamilton decomposition, Cartesian product}}
\usepackage[capitalise,noabbrev]{cleveref}
\input{notation}
\input{lean-status}
\begin{document}
\title[Hamilton decompositions of transposition graphs]{Hamilton decompositions of transposition graphs\\ and Cartesian products}
\author{Emma Vine}
\email{emma.vine000@gmail.com}
\date{December 30, 2026}
\begin{abstract}
We prove the conjectures of Shi and Niu on the complete transposition
graph and of Shi and Lu on the bubble-sort graph for all sufficiently
large $n$. In both cases the edges on the $n!$ permutations split into
Hamilton cycles and, when the degree is odd, one perfect matching.
More generally, we treat symmetric
generating sets of the symmetric and alternating groups with bounded
supports and low incidence at each letter. We also obtain decompositions
of Cartesian products of many connected regular graphs of polynomially
bounded order, subject to a bound on the largest degree. These include
all sufficiently large Cartesian powers of the Petersen graph.
For each family we count the decompositions up to a factor
$\exp(o(ND))$, where $N$ is the number of vertices and $D$ the degree.
\leanabstract
\end{abstract}
\maketitle
\input{introduction}
\input{criterion}
\input{moves}
\input{energy}
\input{groups}
\input{products}
\input{parameters}
\leansection
\input{disclosure}

\input{references}
\end{document}

%% file: notation.tex
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\newtheorem*{criterion}{Decomposition criterion}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\En}{\mathcal E}
\newcommand{\Dec}{\mathcal D}

\newcommand{\CT}{\mathrm{CT}}
\newcommand{\boxprod}{\mathbin{\square}}
\newcommand{\Prob}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\eps}{\varepsilon}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.1em #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

%% file: lean-status.tex
\newcommand{\leanabstract}{The existence and counting statements for all these families have been verified in Lean 4.}
\newcommand{\leansection}{%
\section*{Formal verification}

The accompanying development uses Lean 4.36.0 and Mathlib 4.36.0.
The statements appear in \texttt{Challenge.lean}, with the proofs
imported by \texttt{Solution.lean}. In the namespace
\texttt{PermutationDecompositions}, the two parts of \cref{thm:swaps}
are \texttt{complete\_transpositions} and \texttt{bubble\_sort}.
The other results are \texttt{small\_supports} for \cref{thm:perm},
\texttt{many\_factors} for \cref{thm:prod} and
\texttt{petersen\_powers} for \cref{cor:petersen}.
Each conclusion includes regularity, positivity of the count and
the inequality in \eqref{eq:count}. The counted objects are sets
of sets of undirected edges. A cycle is the edge set of a Hamilton
cycle in the sense of Mathlib. The matching, when required, is the
edge set of a perfect matching subgraph.

For \cref{thm:perm}, Lean uses any faithful permutation representation
of a finite group whose image contains $A_n$. The image is $A_n$ or
$S_n$, since $A_n$ has index two for $n\ge2$.
The representation identifies the Cayley graph with the graph on
its image. All thresholds come after the fixed parameters and
$\eps$, and before the choice of graph.

The proof imports the formalized counting criterion of~\cite{Exact}
in the polynomial degree range. Its gap hypothesis is already in
the form of (G1). The random map used there is the restriction to
the fixed pattern. The stages are numbered from zero in Lean, so the
even stages map to the lower level. The proof of \cref{lem:diam}
uses stabilization of sets of short words of bounded support in
place of the conjugacy graph. The observation about the Petersen graph itself having no Hamilton
cycle is outside the formalization. No numerical threshold, small-order
classification or assertion about historical priority is formalized.
}

%% file: introduction.tex
\section{Two sets of transpositions}\label{sec:intro}

Arrange all $n!$ permutations in a cyclic list so that consecutive
permutations differ by a transposition. How many such lists can we
form without repeating any unordered pair of consecutive permutations?
We consider two choices of exchanges.
In the \emph{complete transposition graph} $\CT_n$ one may exchange
any two positions. In the \emph{bubble-sort graph} $B_n$ one may
exchange positions $i$ and $i+1$ for $1\le i<n$.

An \emph{exact Hamilton decomposition} of a finite simple $D$-regular
graph $G$ is a partition of its edges into $\lfloor D/2\rfloor$
Hamilton cycles and, if $D$ is odd, one perfect matching.
Write $\Dec(G)$ for the number of these partitions on the given
vertex set. Cycles are unoriented and unordered. If $N=|V(G)|$,
our counting estimate is
\begin{equation}\label{eq:count}
  \Dec(G)>0,\qquad
  \left|\log\Dec(G)-\frac{ND}{2}(\log D-2)\right|\le \eps ND .
\end{equation}
All logarithms are natural. We take $\eps>0$ arbitrarily small
before the threshold on the order.

\begin{theorem}\label{thm:swaps}
For every $\eps>0$ and all sufficiently large $n$, \eqref{eq:count}
holds for both $\CT_n$ and $B_n$, with $N=n!$ and degrees
$\binom n2$ and $n-1$, respectively.
\end{theorem}

Thus we obtain $\lfloor n(n-1)/4\rfloor$ cycles in $\CT_n$ and
$\lfloor(n-1)/2\rfloor$ in $B_n$. The matching is present in $\CT_n$
for $n\equiv2,3\pmod4$ and in $B_n$ for even $n$.
The theorem gives no explicit cutoff and does not settle all intermediate
orders.

Shi and Niu~\cite{SN} posed the decomposition problem for $\CT_n$.
Hung~\cite[Conjecture~3.5]{Hung} asked for $n-1$ edge-disjoint
Hamilton cycles for $n\ge5$, and Hussak~\cite{Hussak} proved this.
For $B_n$ we follow Shi, Niu and Lu~\cite{SNL}, who attribute the
conjecture for both parities to Shi and Lu~\cite{SL} and prove it for
$n=5,6$. Beggas and Neggazi~\cite{BN} show that, for odd $n\ge3$, a
decomposition of $B_n$ gives $(n-1)/2$ edge-disjoint Hamilton cycles
and a disjoint perfect matching in $B_{n+1}$. We know the contents
of~\cite{SL,BN} only through secondary accounts.

In both graphs a given position is involved in few exchanges.
We embed a fixed pattern using moves that change disjoint sets of
coordinates and orient small subgraphs by splitting on a position. These ideas
verify the local hypotheses of the decomposition criterion
in~\cite{Exact}. They also work for Cartesian products.

\subsection{Two general results}
Write $[n]=\{1,\ldots,n\}$ and $S_n,A_n$ for the symmetric and
alternating groups on $[n]$. For a permutation $t$ let
$L_t=\{i:t(i)\ne i\}$. In $\operatorname{Cay}(\Gamma,T)$ the
neighbours of $x$ are the elements $xt$ with $t\in T$.
Put $b=1701$, the dimension used in the criterion.

\begin{theorem}\label{thm:perm}
Fix an integer $s\ge2$ and $\eps>0$. For all sufficiently large $n$,
let $\Gamma=S_n$ or $A_n$ and let $T=T^{-1}\subseteq\Gamma\setminus
\{1\}$ generate $\Gamma$. Suppose $|L_t|\le s$ for all $t\in T$ and
\begin{equation}\label{eq:incidence}
  2bs\,|\{t\in T:i\in L_t\}|\le |T| \qquad(i\in[n]).
\end{equation}
Then \eqref{eq:count} holds for $\operatorname{Cay}(\Gamma,T)$,
with $N=|\Gamma|$ and $D=|T|$.
\end{theorem}

In particular the conclusion holds eventually along any sequence
with bounded supports and maximum incidence $o(D)$. The point at
which~\eqref{eq:incidence} starts to hold may depend on the sequence.
The hypothesis excludes the star of transpositions through a fixed
letter. There are connected Cayley graphs of arbitrarily large degree
with no Hamilton decomposition~\cite{BD}.

\begin{proof}[Proof of \cref{thm:swaps} from \cref{thm:perm}]
Both sets of transpositions generate $S_n$, since adjacent exchanges
can sort any list. Use $s=2$. The largest incidences are $n-1$ and
at most $2$, respectively. Their ratios to the degrees tend to zero.
\end{proof}

In the Cartesian product $G_1\boxprod\cdots\boxprod G_r$ two tuples
are adjacent when they agree outside one coordinate $i$ and the
two entries there form an edge of $G_i$.

\begin{theorem}\label{thm:prod}
Fix $C>0$, $0<\eta<1$ and $\eps>0$. For all sufficiently large $r$,
let $G_1,\ldots,G_r$ be connected regular graphs with orders $m_i\le r^C$
and degrees $d_i\ge1$. Write $D=\sum_i d_i$ and suppose
\begin{equation}\label{eq:dominance}
 \max_i d_i\le D^{1-\eta}.
\end{equation}
Their Cartesian product satisfies \eqref{eq:count} with
$N=\prod_i m_i$ and degree $D$.
\end{theorem}

For bounded orders the degree condition holds eventually since
$D\ge r$. In this case Geisler~\cite[Theorem~1.2]{Geisler}
obtained a Hamilton cycle for sufficiently many factors.
A related question of Bermond~\cite{Bermond,West} concerns the product
of two graphs each already decomposed into Hamilton cycles.
The rank of a factor is the number of cycles in its decomposition.
See Stong~\cite{Stong} for several cases, Goel~\cite{Goel} when at
least one rank is large, and the recent announcement of
Rutz~\cite{Rutz} for all positive ranks.
Here the factors need not even contain a Hamilton cycle.

\begin{corollary}\label[corollary]{cor:petersen}
For the $r$-fold Cartesian power of the Petersen graph, \eqref{eq:count}
holds for every $\eps>0$ and all sufficiently large $r$, with
$N=10^r$ and $D=3r$.
\end{corollary}

\begin{proof}
The Petersen graph has as vertices the ten pairs from a five-element
set, with disjointness as adjacency. It is cubic and connected, since
two intersecting distinct pairs have a common neighbour. Apply
\cref{thm:prod} with $C=1$ and $\eta=1/2$.
\end{proof}

For comparison, the Petersen graph itself has no Hamilton cycle.
Label its vertices $x_i=\{2i,2i+1\}$, $y_i=\{2i+2,2i+4\}$ modulo $5$.
The edges are $x_ix_{i+1}$, $y_iy_{i+2}$ and the spokes $x_iy_i$.
A Hamilton cycle would use two or four spokes. With two, their
indices would have to be adjacent in both pentagons, which is
impossible. With four, say omitting $x_0y_0$, the edges at
$x_0$ and $y_0$ are forced. So is $y_1y_4$, since $y_3$ and $y_2$
already have both incident cycle edges. This closes the five-cycle
$x_0x_1y_1y_4x_4x_0$.

%% file: criterion.tex
\section{A criterion for decomposition and counting}\label{sec:criterion}

We give the form of the criterion we need, including how its constants
are chosen. Let $G$ have $N$ vertices and degree $D>0$, and put
$w=\lceil\log(2N)\rceil$. If $G$ is bipartite, let $I,J$ be its two
parts in a fixed bipartition. They have the same size by regularity.
Otherwise put $I=J=V(G)$. In both cases let $M=|I|=|J|$ and set
\[
  W_{xy}=D^{-1}\mathbf 1_{\{x\sim y\}}\qquad(x\in I,\ y\in J).
\]
The two copies of a vertex in the second case have distinct roles
as a row and a column. Write $H$ for the graph on the $850$-sets
and $851$-sets of $[b]$, with inclusion as adjacency.

\begin{criterion}
Fix $0<a<1$, $B\ge1$, $R\ge2$ and a function $w_0\colon\N\to\N$.
Suppose $D\le w^R$ and the following conditions hold.
\begin{enumerate}
\item[\textup{(G1)}] For all real $f$ on $I$ and $g$ on $J$, some
$c\in\R$ satisfies
\[
 w^{-B}\left(\sum_{x\in I}(f(x)-c)^2+\sum_{y\in J}(g(y)-c)^2\right)
 \le \sum_{x\in I,y\in J} W_{xy}(f(x)-g(y))^2.
\]
\item[\textup{(G2)}] For each $E\in\N$ with $w\ge w_0(E)$,
if $S\subseteq I$, $T\subseteq J$ and $|S|,|T|\le w^E$, the
Euclidean operator norm of $W_{S,T}$ is at most $w^{-a}$.
\item[\textup{(G3)}] There is a random injective map $\phi$ of $H$
to $G$ taking edges to edges, the lower level to $I$ and the upper
level to $J$. For distinct vertices $P,Q$ of $H$,
\[
 \Prob(\phi(Q)=y\mid \phi(P)=x)\le w^{-a}
\]
whenever the conditioning event has positive probability.
\item[\textup{(G4)}] Each $\phi(P)$ is uniform on its designated side.
For adjacent $P,Q$ in $H$ and all $x,y$,
\[
 \Prob(\phi(P)=x,\ \phi(Q)=y)\le 2/(MD).
\]
\end{enumerate}
Then, for every $\eps>0$, \eqref{eq:count} holds for all sufficiently
large $N$, uniformly over the graphs satisfying these conditions.
\end{criterion}

\begin{proof}
Apply~\cite[Definition~4.1 and Theorem~4.3]{Exact}. Since $W$ is doubly stochastic,
the eigenvalues of the symmetric matrix with off-diagonal blocks
$W,W^\top$ and zero diagonal blocks are the signed singular values
of $W$. Writing $A$ for this matrix, the quadratic form of $\mathrm{Id}-A$
is the right side of (G1). The minimum over $c$ on the left removes
the constant direction. Thus (G1) gives the required bound on the
second singular value.

By~\cite[Lemma~3.1]{Exact} the fixed pattern in that theorem embeds
in $H$, its left places in the lower level. Restrict $\phi$ to this
embedding. Take $\rho=1/2$, $C_1=2$ and an integer
$\Theta\ge\max\{1000(B+2)+1,R/2\}$ in the notation of~\cite{Exact}.
We are in the range $D\le w^{2\Theta}$. Uniformity of each image makes
the discrepancy in condition (G4)(a) of that paper zero, so the zero
flow suffices. The bound on a pair of adjacent images supplies the
remaining requirement.
\end{proof}

We first prove (G2)--(G4) from two properties of moves in a graph.
For (G1) we use walks, with separate arguments for the two families.
We choose the exponents and the function $w_0$ in \cref{sec:parameters}.

%% file: moves.tex
\section{Moves with disjoint supports}\label{sec:moves}

Suppose the vertices have coordinates indexed by a finite set
$\Omega$, with different vertices distinguished by their coordinates.
We have $D$ permutations $R_t$ of the vertex set, called moves.
At each $x$, the $R_t x$ run through the neighbours of $x$ exactly
once. Move $t$ changes precisely the coordinates in a nonempty
set $L_t\subseteq\Omega$, independently of $x$. We require
$R_t R_u=R_u R_t$ whenever $L_t\cap L_u=\varnothing$.

\subsection{Random copies}
Suppose that
\begin{equation}\label{eq:room}
 |\{u:L_u\cap L_t\ne\varnothing\}|\le D/(2b)
 \qquad\text{for every }t.
\end{equation}

\begin{lemma}\label[lemma]{lem:cube}
Under \eqref{eq:room} there is a random embedding of $H$ satisfying
\textup{(G4)} and the conditional bound in \textup{(G3)} with $2/D$
in place of $w^{-a}$.
\end{lemma}

\begin{proof}
Choose an ordered $b$-tuple $(t_1,\ldots,t_b)$ uniformly among those
with pairwise disjoint supports. Such tuples exist, as fewer than $b$
previous choices exclude at most $(b-1)D/(2b)$ moves. Moreover,
given all entries except $t_j$, the conditional law of $t_j$ is
uniform over at least $D/2$ moves. Choosing the axes successively
and uniformly among the remaining options need not give this law.

Independently choose $X$ uniformly in $I$. For $P\subseteq[b]$ put
\[
  R_P^*=\prod_{j\in P}R_{t_j},\qquad \phi(P)=R_P^*X .
\]
The product is independent of the order. The coordinates where
$\phi(P)$ differs from $X$ form exactly $\bigcup_{j\in P}L_{t_j}$,
since each changes once. These unions distinguish the subsets.
Changing one bit gives an edge by commutation. When $G$ is bipartite
each move interchanges $I$ and $J$, so the two levels of $H$ land
on the prescribed sides since $850$ is even. Each image is uniform
on its side even given the tuple, because $R_P^*$ restricts to
a bijection from $I$ onto that side.

Take distinct $P,Q$ in $H$. For a joint probability we can exchange
$(P,x)$ and $(Q,y)$, so take $j\in Q\setminus P$. Condition on all
axes except $t_j$. The event $\phi(P)=x$ determines $X$, if possible,
and costs probability $1/M$ in this case. It does not restrict $t_j$.
Now $\phi(Q)=y$ prescribes $R_{t_j}$ at the fixed vertex
$R_{Q\setminus\{j\}}^*X$. There is at most one such move.
Consequently
\begin{equation}\label{eq:two}
  \Prob(\phi(P)=x,\ \phi(Q)=y)\le \frac{2}{MD}.
\end{equation}
Dividing by the marginal $1/M$ when positive proves the conditional
bound in either order.
\end{proof}

\subsection{Small sets}
For a real $h\ge0$, suppose that every nonempty $X\subseteq\Omega$
contains a coordinate $i$ with
\begin{equation}\label{eq:thin}
 |\{t:i\in L_t,\ L_t\subseteq X\}|\le h .
\end{equation}

\begin{lemma}\label[lemma]{lem:local}
Under \eqref{eq:thin}, for $k\ge1$ and $|S|,|T|\le k$,
\begin{equation}\label{eq:local}
 \norm{W_{S,T}}^2\le\frac{4h\log(2k)}{D\log 2}.
\end{equation}
\end{lemma}

\begin{proof}
Every nonempty set $U$ of vertices contains a vertex with at most
$h\log_2|U|$ neighbours in $U$. For a singleton this is immediate.
Otherwise let $X$ be the set of coordinates that vary in $U$ and
choose $i$ as in~\eqref{eq:thin}. Split $U$ according to whether the
$i$-th coordinate has one particular value occurring in $U$.
Both sides are nonempty. Keep a smaller side $U'$. A move across
the split must change $i$ and have its whole support in $X$.
Each vertex retained thus loses at most $h$ neighbours. Induction
inside $U'$ gives the assertion since $|U'|\le|U|/2$.

Orient the edges on $S\cup T$ by repeatedly removing a vertex of
small degree as above and directing its remaining incident edges
outwards. The outdegrees are at most $K=h\log_2(2k)$ and the
indegrees at most $D$. For any real $f,g$ on $S,T$, Cauchy--Schwarz
gives
\[
 \left(\sum_{\substack{x\in S,\ y\in T\\x\to y}} |f(x)g(y)|\right)^2
 \le K\sum_{x\in S} f(x)^2\cdot D\sum_{y\in T}g(y)^2 .
\]
For the opposite orientation the roles of the two bounds are
exchanged. This argument also applies when $S$ and $T$ overlap.
Take square roots, add the two bounds and divide by $D$. This
gives $\norm{W_{S,T}}\le 2\sqrt{K/D}$ and hence \eqref{eq:local}.
\end{proof}

%% file: energy.tex
\section{Two energy estimates}\label{sec:energy}

For $\sigma\in\{1,-1\}$ define
\[
  \En_\sigma(f)=\sum_{x\sim y}(f(x)-\sigma f(y))^2 ,
\]
counting both orientations of every edge. Write $\En_+$ and
$\En_-$ for the two energies. We seek a common constant $L$ such that
for every $f\colon V(G)\to\R$,
\begin{align}
  \min_{c\in\R}\sum_x(f(x)-c)^2 &\le L\En_+(f),\label{eq:ordinary}\\
  \sum_x f(x)^2 &\le L\En_-(f)
     &&\text{if $G$ is nonbipartite}.\label{eq:minus}
\end{align}

\begin{lemma}\label[lemma]{lem:gap}
Equations~\eqref{eq:ordinary} and~\eqref{eq:minus} imply \textup{(G1)}
provided $2DL\le w^B$.
\end{lemma}

\begin{proof}
Let $Q$ denote the right side of (G1). In the bipartite case take the
function equal to $f$ on $I$ and $g$ on $J$. Its ordinary energy is
$2DQ$. Apply~\eqref{eq:ordinary}.

Otherwise $I=J=V(G)$. Set $u=(f+g)/2$ and $v=(f-g)/2$. On each
oriented edge the sum of $(u(x)-u(y))^2$ and $(v(x)+v(y))^2$ is the
average of $(f(x)-g(y))^2$ and $(f(y)-g(x))^2$. Thus
$\En_+(u)+\En_-(v)=DQ$. For a minimizing $c$ in~\eqref{eq:ordinary}
for $u$,
\[
 \sum_x\big((f(x)-c)^2+(g(x)-c)^2\big)
 =2\sum_x\big((u(x)-c)^2+v(x)^2\big)\le 2LDQ .
\]
This proves (G1) in both cases.
\end{proof}

We use two elementary facts about walks. If $F$ has values in a
Euclidean space and $\norm{F(x)-\sigma F(y)}^2\le A$ on each edge,
then on a walk of length $\ell$ from $x$ to $z$,
\begin{equation}\label{eq:walk}
 \norm{F(x)-\sigma^\ell F(z)}^2\le \ell^2 A .
\end{equation}
Indeed, telescope the successive differences with coefficients
$1,\sigma,\ldots,\sigma^{\ell-1}$ and use the triangle inequality.
Also, in a connected nonbipartite graph of diameter at most $m$,
through each $x$ there is an odd closed walk of length at most $2m+1$.
Colour the vertices by the parity of their distances from $x$.
An edge with both ends of the same colour, together with shortest
paths from $x$ to its ends, gives such a walk.

%% file: groups.tex
\section{Permutation groups}\label{sec:groups}

Assume the hypotheses of \cref{thm:perm}, with $n\ge s+5$. A vertex
$x$ has coordinates $(x(1),\ldots,x(n))$. Right multiplication
$R_t x=xt$ changes just the coordinates in $L_t$ by injectivity of $x$.
Disjointly supported permutations commute. Summing
\eqref{eq:incidence} over the at most $s$ letters in $L_t$ proves
\eqref{eq:room}.

\subsection{Local incidence}
For $X\subseteq[n]$, $|X|=m\ge1$, there are at most $m^{2s}$
permutations supported on at most $s$ letters of $X$ and fixing
the complement. Record the ordered pairs $(i,t(i))$ for the moved
letters in increasing order of $i$, padding to $s$ pairs with $(j,j)$
for one fixed $j\in X$. This code determines the permutation.
In particular $D\le n^{2s}$. Since $\Gamma$ is transitive, the
supports of the generators cover $[n]$, whence $n\le sD$.

Set $\eta=1/(2s+1)$. The minimum over $i\in X$ of the count
in~\eqref{eq:thin} is at most $m^{2s}$, and it is also at most $sD/m$
by summing over $i$. Use the first bound for $m\le D^\eta$ and
the second otherwise. This gives~\eqref{eq:thin} with
$h=sD^{1-\eta}$.

\subsection{Short words}
\begin{lemma}\label[lemma]{lem:diam}
Every element of $\Gamma$ has word length at most $n^{2s+5}$ in $T$.
\end{lemma}

\begin{proof}
Put $Q=n^{2s}$. For $t\in T$ its conjugacy class under $\Gamma$ has
size at most $Q$ by the code above. Join each conjugate to its
conjugates by elements of $T$. This undirected graph is connected
since $T$ generates $\Gamma$. A path of length at most $Q-1$ from
$t$ therefore expresses each conjugate by a word of length at most
$1+2(Q-1)=2Q-1$. The same bound holds for conjugation by $S_n$. Indeed, an
odd conjugator can be made even by multiplying it on the right by a
transposition of two fixed points of $t$.

Take $t\in T$, a moved letter $i$, and a fixed letter $j$.
For $\tau=(i\,j)$ we have
\[
  (\tau t\tau)t^{-1}=(i\,j)(t(i)\,j).
\]
The right side is a $3$-cycle. Conjugating this identity by arbitrary
permutations and applying the preceding bound to $t$ and $t^{-1}$
gives every $3$-cycle in length at most $4Q-2$, hence certainly $4Q+2$.

Every permutation is a product of at most $n$ transpositions, by
writing each cycle separately. For an even permutation, pair these
transpositions consecutively. Two transpositions cancel, give a
$3$-cycle or, when disjoint, give two $3$-cycles by the identity
\[
 (i\,j)(k\,l)=(i\,j)(j\,k)(j\,k)(k\,l).
\]
Thus at most $n$ three-cycles suffice. If $\Gamma=S_n$, one member
of $T$ is odd, so one further step suffices for odd permutations.
Finally $n(4Q+2)+1\le n^{2s+5}$.
\end{proof}

\subsection{Energy under translation}
Write $m=n^{2s+5}$. For a real function $f$ on $\Gamma$ consider
the vector $F(u)=(f(xu))_{x\in\Gamma}$. For $u\sim v$,
\[
  \norm{F(u)-\sigma F(v)}^2
  =\sum_{x\in\Gamma}(f(xu)-\sigma f(xv))^2 \le \En_\sigma(f),
\]
since left translation preserves adjacency and the starting vertices
$xu$ are distinct. With $\sigma=1$, apply \eqref{eq:walk} from the
identity to $u$ along a word from \cref{lem:diam}. Averaging in $u$ gives
\[
  \frac1N\sum_{x,y\in\Gamma}(f(x)-f(y))^2
  \le m^2\En_+(f).
\]
For some $y$ the sum over $x$ is at most this bound, so $c=f(y)$
works in~\eqref{eq:ordinary}. In the nonbipartite case take
$\sigma=-1$ and an odd closed walk at the identity of length at most
$2m+1$. Equation~\eqref{eq:walk} gives
$4\sum_x f(x)^2\le(2m+1)^2\En_-(f)$. Both estimates hold with
\begin{equation}\label{eq:Lperm}
 L=(2m+1)^2.
\end{equation}

%% file: products.tex
\section{Cartesian products}\label{sec:products}

Assume the hypotheses of \cref{thm:prod}. In a Cartesian product each
edge changes just one coordinate. We need to index the neighbours
by permutations even if the factors have few automorphisms.

\subsection{The moves}
For factor $G_i$, put its adjacency relation between two copies of its
vertices. This bipartite graph is $d_i$-regular. A set of $k$ vertices
on the left sends out $kd_i$ edges, and each right neighbour receives
at most $d_i$. By Hall's theorem there is a perfect matching.
Removing it and repeating partitions the relation into $d_i$
bijections. Extend each to a permutation of the whole product by
changing only coordinate $i$.

The resulting $D$ moves list the neighbours of every vertex without
repetition, and moves on different coordinates commute. Since every
move in direction $i$ has support $\{i\}$, the number meeting that
support is exactly $d_i$. Thus \eqref{eq:room} holds once $D^\eta\ge 2b$,
and \eqref{eq:thin} holds with $h=D^{1-\eta}$.

\subsection{Energy in the fibres}
Let $m\ge1$ bound all $m_i$. We show that
\eqref{eq:ordinary} and~\eqref{eq:minus} hold with
\begin{equation}\label{eq:Lprod}
   L=r^2 m(2m+1)^2 .
\end{equation}
The $i$-fibre through $x$ is the copy of $G_i$ obtained by fixing all
coordinates other than $i$. Let $A_i^\sigma(x)$ be the energy of the
restriction of $f$ to that fibre, counting both orientations.
Each fibre occurs $m_i$ times in the sum over $x$. Hence
\begin{equation}\label{eq:fibres}
 \sum_x A_i^\sigma(x)\le m\,\En_\sigma(f).
\end{equation}
Two points $z,z'$ in the same fibre are joined there by a path of
length at most $m$. Applying \eqref{eq:walk} inside the fibre yields
$(f(z)-f(z'))^2\le m^2 A_i^+(z)$, since each squared edge difference
is one of the summands in the fibre energy.

Choose $X,Y$ independently and uniformly on the product. Starting
from $X$, replace coordinates $1,\ldots,r$ in order by those of $Y$.
At step $i$ the initial vertex $Z$ is uniform, having the first $i-1$
coordinates of $Y$ and the remaining coordinates of $X$. By
\eqref{eq:fibres} the expected squared change in $f$ at this step is
at most $m^3\En_+(f)/N$. By Cauchy--Schwarz,
\[
  N\,\E\big[(f(X)-f(Y))^2\big]\le r^2 m^3\En_+(f).
\]
Choose a value of $Y$ with conditional expectation no larger than
this average to obtain~\eqref{eq:ordinary}.

If the product is nonbipartite then some $G_i$ is nonbipartite,
since otherwise adding the factor colours modulo two would give
a bipartition. In each fibre of this direction use an odd closed
walk through $x$ of length at most $2m+1$. By \eqref{eq:walk},
$4 f(x)^2\le(2m+1)^2 A_i^-(x)$. Summing and
using~\eqref{eq:fibres} gives~\eqref{eq:minus} with \eqref{eq:Lprod}.

%% file: parameters.tex
\section{Choice of parameters}\label{sec:parameters}

\begin{proof}[Proof of \cref{thm:perm,thm:prod}]
Write $r=n$ in the permutation case. We use a fixed integer $p$ and
an exponent $\eta$ as follows.
\[
\begin{array}{c|cc}
 &p&\eta\\ \hline
 \text{permutations}& 2s+5 & 1/(2s+1)\\
 \text{products}& \lceil C\rceil+2 & \text{as in \cref{thm:prod}}
\end{array}
\]
In both cases we may use $h=pD^{1-\eta}$ in \cref{lem:local}.
For all sufficiently large $r$,
\begin{equation}\label{eq:growth}
  2^r\le4N,\qquad N\le(r^p)^r,\qquad r\le pD,\qquad
  D\le r^p,\qquad L\le r^{4p+4}.
\end{equation}
For permutations use $r!/2\le N\le r!$, $2^r\le 2r!$,
the incidence estimates of \cref{sec:groups}, and \eqref{eq:Lperm}.
For products we have $2\le m_i\le r^{p-1}$, so
$2^r\le N\le(r^p)^r$ and $r\le D\le r^p$.
In~\eqref{eq:Lprod} take $m=r^p$ and use $2m+1\le rm$.

Thus $r\le4w$ for large $r$, since $r\log 2\le\log 2+w$.
Also $w\le 2+rp\log r\le r^4$, and $r\le D^2$ for large $r$.
Consequently
\begin{equation}\label{eq:conversion}
 r\le w^2,\qquad w\le D^8 .
\end{equation}
Choose
\[
  a=\eta/32,\qquad B=10p+10,\qquad R=2p .
\]
Then $D\le w^R$ and $2DL\le r^{5p+5}\le w^B$, proving (G1)
by \cref{lem:gap}. Moreover $w^{4a}\le D^\eta\le D$ by
\eqref{eq:conversion}. For $w^a\ge 2b$ we have $D^\eta\ge 2b$
and $2/D\le w^{-a}$, so \cref{lem:cube} supplies (G3) and (G4).

For each fixed $E\in\N$ choose $w_0(E)$ so that for all $w\ge w_0(E)$,
\[
  4p\log(2w^E)\le w^{2a}\log 2.
\]
This is possible since $\log w=o(w^{2a})$. Taking $k=w^E$ in
\cref{lem:local}, the right side of \eqref{eq:local} is now at most
$w^{2a}/D^\eta\le w^{-2a}$. This verifies (G2).

All the data of the criterion, including the whole function $w_0$,
are fixed before the choice of graph. Apply the criterion with the
given $\eps$. By \eqref{eq:growth} its threshold on $N$ holds
uniformly once $r$ is sufficiently large.
\end{proof}

%% file: disclosure.tex
\section*{Use of artificial intelligence}

The author directed the project and selected the problems and results.
Astra 6.3, used through Codex, developed the original arguments.
Astra 6.3 also developed the common proof for the two families, wrote
the Lean formalization and the manuscript, and checked references.
Separate sessions of the same model were used for mathematical review
and for the audit of the formal statements. Claude Opus 5.6 (Anthropic)
was used for a further literature search, a last check of the formal
statements and small edits of the text. No human expert has reviewed
the proofs.